\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Pb}{\mathbb P}

\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\one}{\mathbf 1}
\newcommand{\En}{\mathcal E}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Var}{Var}

\title{Almost Sure Convergence of the Averaging Process\\ on Infinite Graphs}
\hypersetup{pdftitle={Almost Sure Convergence of the Averaging Process on Infinite Graphs},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Every vertex of an infinite connected graph of bounded degree holds a number. At rate $1$ every edge replaces the numbers at its two ends by their average. The initial numbers are independent and identically distributed with a finite mean $\mu$. It was conjectured that the number at every vertex converges to $\mu$ almost surely. This was known if the initial numbers are in $L^p$ for some $p>4$. We show:
\begin{itemize}[leftmargin=1.5em]
\item The conjecture holds on $\Z^d$ for every $d\ge1$, and on all graphs with the same bounds for the volume of balls and for the heat kernel.
\item On every infinite connected graph of bounded degree, $p>2$ is enough.
\item For every $p<2$ there are a connected graph of bounded degree and nonnegative initial numbers in $L^p$ for which the number at some vertex is almost surely unbounded in time. So the conjecture does not hold on all graphs of bounded degree, and the critical exponent for this class is $2$.
\end{itemize}
The first result uses an almost sure heat kernel bound for the averaging process, and the second a bound of order $r/s$, for $r\ge1$, for the second moment of the change between the times $s$ and $s+r$.
\end{abstract}

\section{Introduction}

Let $G=(V,E)$ be an infinite connected graph with degrees at most $D$. Every edge has an independent Poisson clock of rate $1$. In the \emph{averaging process} every vertex $v$ holds a number $f_t(v)$, and when the clock of an edge $xy$ rings, the numbers at $x$ and $y$ are both replaced by their average. Let the initial values $f_0(v)$ be independent and identically distributed with a finite mean $\mu$.

In~\cite{GV} it was shown that $f_t(v)\to\mu$ in $L^2$ if $\E f_0^2<\infty$, and it was called natural to conjecture that $f_t(v)\to\mu$ almost surely whenever the mean is finite. In~\cite{EPP} it was shown that $f_t(v)\to\mu$ in $L^p$ for initial values in $L^p$, for every $p\ge1$, and that the convergence is almost sure if $p>4$. The case of a finite mean is stated there as an open question. We answer it: it is true on grids, and it is not true on all graphs of bounded degree.

Let $B(x,r)$ be the ball of radius $r$ about $x$. Let $p_t(x,y)$ be the heat kernel of the walk that crosses each edge at rate $\frac12$.

\begin{theorem}[a finite mean suffices on grids]\label{grid}
Suppose that for some $d\ge1$ and constants $C,c>0$
\begin{equation}\label{hyp}
|B(x,r)|\le Cr^d\ (r\ge1),\qquad p_t(x,y)\le Ct^{-d/2}\exp\bigl(-c\,\dist(x,y)/\sqrt t\bigr)\ (t\ge1)
\end{equation}
for all $x,y\in V$. If $\E|f_0|<\infty$, then $f_t(o)\to\mu$ almost surely for every $o\in V$.
\end{theorem}

This covers $\Z^d$ for every $d\ge1$. It also covers the Cayley graphs of finitely generated groups of polynomial growth, for which Gaussian upper bounds for the heat kernel are classical~\cite{HS}.

\begin{theorem}[all graphs of bounded degree]\label{two}
If $\E f_0^2(\log^+|f_0|)^3<\infty$, in particular if $f_0\in L^p$ for some $p>2$, then $f_t(o)\to\mu$ almost surely for every $o\in V$.
\end{theorem}

\begin{theorem}[unbounded values]\label{counter}
Let $b\ge3$ be an integer and
\[
p_b=\frac{\ln(b+1)+\ln b}{\ln(b+1)+\ln2}>1 .
\]
There are an infinite connected graph with degrees at most $b+2$ and a vertex $o$ such that for every $p\in[1,p_b)$ there are independent and identically distributed $f_0(v)\ge0$ in $L^p$ with $\limsup_{t\to\infty}f_t(o)=\infty$ almost surely.
\end{theorem}

Here $p_3\approx1.195$, and $p_b\to2$ as $b\to\infty$. So over the class of all graphs of bounded degree, $L^p$ suffices for every $p>2$ and for no $p<2$. For $p=1$ the graph with $b=3$, whose degrees are at most $5$, shows that a finite mean is not enough in general.

\begin{proposition}\label{nonam}
If $G$ is non-amenable and $\E|f_0|\log^+|f_0|<\infty$, then $f_t(o)\to\mu$ almost surely for every $o\in V$.
\end{proposition}

\paragraph{Ideas.} The value $f_t(o)$ is an average of the initial values with random weights $m_t(v)$ that depend on the clocks only. On a grid we show that almost surely, for all large $t$,
\begin{equation}\label{claim}
m_t(v)\le Ct^{-d/2}\min\Bigl(1,\Bigl(\frac{\dist(o,v)}{\sqrt t}\Bigr)^{-d-1}\Bigr)\qquad\text{for all }v .
\end{equation}
With such a bound the strong law of large numbers on balls controls the contribution of large initial values at all times at once. In general, large weights cannot be excluded, and the supremum over the many update times in $[T,2T]$ has to be controlled in another way. For this we bound the second moment of $f_{s+r}(o)-f_s(o)$ by $\Var(f_0)(r+2)/(2s)$, by an energy argument with the inverse of the Laplacian, and sum over dyadic blocks.

The graph of Theorem~\ref{counter} is a ray from $o$ with trees of branching number $b$ attached to it, and each leaf of a tree is a vertex of its own copy of $\Z^2$. A very large initial value near a leaf keeps the value of the leaf large for a time of order $T$. In this time the $n$ edges on the path from the leaf to $o$ ring at least once in the right order without a disturbance, and then $o$ receives a fraction $2^{-n}$ of the large value. A tree of depth $L$ has $b^L$ leaves, and for $b\ge3$ this outweighs the loss.

\paragraph{Related work and scope.} On $\Z^d$ a central limit theorem in probability for the weights and the order of their sum of squares in expectation are shown in~\cite{Ei}. Consensus times on finite graphs for initial values with $p$ moments are studied in~\cite{Z}. We treat full averages; in~\cite{GV} the two values may also move only a part of the way towards each other. The graph of Theorem~\ref{counter} is built for this purpose and is not transitive. The case $p=2$ for all graphs, the case $p\le2$ for amenable transitive graphs that are not covered by Theorem~\ref{grid}, and a finite mean alone on non-amenable graphs are open. To our knowledge the results are new.

\section{Notation and tools}

For an edge $e=xy$ put $q_e=\one_x-\one_y$ and $\delta_eh=h(x)-h(y)$. A ring of $e$ replaces $h$ by $h-\frac12(\delta_eh)q_e$. So $f_t=M_tf_0$ with a random doubly stochastic matrix $M_t$ that depends on the clocks only. Since the order of the rings can be reversed, $M_t$ and its transpose have the same law. Let
\[
m_t(v)=M_t(o,v),\quad Q_t=\sum_vm_t(v)^2,\quad\En(h)=\sum_e(\delta_eh)^2,\quad\mathcal Lh(x)=\tfrac12\sum_{y\sim x}(h(y)-h(x)).
\]
Then $-\ip{\mathcal Lh}h=\frac12\En(h)$, and $P_t=e^{t\mathcal L}=\E M_t$ has the kernel $p_t$. For fixed $t$, $m_t$ has the law of the \emph{fragmentation process} at time $t$: start with the mass $1$ at $o$ and let each ring average the masses at the two ends of the edge. As processes in $t$ the two are different. Statements about the law of $m_t$ at one fixed time use the fragmentation process, in which $Q_t$ does not increase.

We use two results of~\cite{EPP} for infinite graphs: $\Pb(Q_t\ge6t^{-1/2})\le e^{-t/30}$ \cite[Lemma~2.2]{EPP}, and the almost sure convergence $f_t(o)\to\mu$ for bounded initial values \cite[Theorem~1.4]{EPP}.

\paragraph{From integer times to real times.} Let $I$ be a closed interval of length at most $1$ with right end $k$, and let $\mathcal B$ be a Borel set. The map $t\mapsto f_t(o)$ is a right-continuous step function, so if $f_t(o)\in\mathcal B$ for some $t\in I$, there is a first such $t$. With conditional probability at least $e^{-D}$ no edge at $o$ rings in $(t,k]$, and then $f_k(o)=f_t(o)$ and $m_k=m_t$. So
\begin{equation}\label{real}
\Pb(f_t(o)\in\mathcal B\text{ for some }t\in I)\le e^D\,\Pb(f_k(o)\in\mathcal B).
\end{equation}
The same holds for the row $m_t$, and for a union of consecutive intervals, with the event on the right that $f_k(o)\in\mathcal B$ for one of the right ends $k$.

\section{Second moments on a general graph}

\begin{lemma}\label{H}
Let $h_0\in\ell^2(V)$ with $K:=\sup_{\eps>0}\ip{h_0}{(\eps-\mathcal L)^{-1}h_0}<\infty$, and let $h_t=M_th_0$. Then $\E|h_t|^2\le(K+|h_0|^2)/(2t)$.
\end{lemma}
\begin{proof}
A ring of $e$ lowers $|h|^2$ by $\frac12(\delta_eh)^2$. So $\frac{d}{dt}\E|h_t|^2=-\frac12\E\En(h_t)$, and $\int_0^\infty\frac12\E\En(h_t)\,dt\le|h_0|^2$. Let $\mathcal G=(\eps-\mathcal L)^{-1}$, a bounded positive operator, and $\varphi=\mathcal Gh$. A ring of $e$ changes $\ip h{\mathcal Gh}$ by
\[
-(\delta_eh)(\delta_e\varphi)+\tfrac14(\delta_eh)^2\ip{q_e}{\mathcal Gq_e}.
\]
First, $\sum_e(\delta_eh)(\delta_e\varphi)=2\ip h{-\mathcal L\mathcal Gh}=2|h|^2-2\eps\ip h{\mathcal Gh}$. Secondly,
\begin{equation}\label{qe}
\ip{q_e}{\mathcal Gq_e}\le2 .
\end{equation}
Indeed, for $\psi=\mathcal Gq_e$ we have $\frac12(\delta_e\psi)^2\le\frac12\En(\psi)=\ip\psi{-\mathcal L\psi}\le\ip\psi{q_e}=\delta_e\psi$. Hence
\[
\tfrac{d}{dt}\E\ip{h}{\mathcal Gh}\le-2\E|h|^2+2\eps\,\E\ip h{\mathcal Gh}+\tfrac12\E\En(h).
\]
Multiply by $e^{-2\eps t}$ and integrate: $2\int_0^te^{-2\eps u}\E|h_u|^2du\le K+|h_0|^2$. Let $\eps\to0$. Since $|h_u|^2$ does not increase in $u$, $t\,\E|h_t|^2\le\int_0^t\E|h_u|^2du\le\frac12(K+|h_0|^2)$. If $h_0$ has finite support, only finitely many edges act on $h$ in a bounded time, and the drifts are bounded by a constant times $|h_0|^2$, so Dynkin's formula applies. For general $h_0\in\ell^2(V)$ take finitely supported $h_0^N\to h_0$. Since $|M_th_0-M_th_0^N|\le|h_0-h_0^N|$, and since $|h|^2$, $\En(h)$ and, for fixed $\eps$, $\ip h{\mathcal Gh}$ are continuous in $\ell^2(V)$, the integrated inequalities pass to the limit before $\eps\to0$.
\end{proof}

In the next three lemmas the initial values are centred, independent and identically distributed with variance $s^2$.

\begin{lemma}\label{grad}
$\E(f_t(x)-f_t(y))^2\le2s^2/t$ for every edge $xy$ and $t>0$.
\end{lemma}
\begin{proof}
The left side is $s^2\E|M_tq_e|^2$ for $e=xy$, since $M_t$ and its transpose have the same law. Use Lemma~\ref{H} with $h_0=q_e$, where $|q_e|^2=2$ and $K\le2$ by~\eqref{qe}.
\end{proof}

\begin{lemma}\label{incr}
$\E(f_{u+r}(o)-f_u(o))^2\le s^2(r+2)/(2u)$ for all $u,r>0$.
\end{lemma}
\begin{proof}
Write the difference as $[P_rf_u(o)-f_u(o)]+[f_{u+r}(o)-P_rf_u(o)]$. The second term has conditional mean zero given the process up to time $u$, so the two terms are orthogonal.

The first term is $\ip{h_0}{f_u}$ with $h_0=P_r\one_o-\one_o$, so its second moment is $s^2\E|M_uh_0|^2$. Let $\nu$ be the spectral measure of $-\mathcal L$ at $\one_o$, which has mass $1$. Then $K\le\int(1-e^{-r\lambda})^2\lambda^{-1}d\nu(\lambda)\le r$ and $|h_0|^2\le1$. Lemma~\ref{H} gives at most $s^2(r+1)/(2u)$.

For the second term, $w\mapsto P_{u+r-w}f_w(o)$ is a martingale on $[u,u+r]$. A ring of $e$ at time $w$ changes it by $-\frac12(\delta_ef_w)(\delta_ep_{u+r-w}(o,\cdot))$. By Lemma~\ref{grad} its variance is at most
\[
\frac14\cdot\frac{2s^2}u\int_0^r\En(p_w(o,\cdot))\,dw=\frac{s^2}{2u}\bigl(1-p_{2r}(o,o)\bigr)\le\frac{s^2}{2u}.\qedhere
\]
\end{proof}

\begin{lemma}\label{max}
For $T=2^k\ge2$, $\E\max_{0\le i\le T}f_{T+i}(o)^2\le C(k+1)^2s^2$ with an absolute constant $C$, where $i$ runs through the integers.
\end{lemma}
\begin{proof}
We have $\E f_T(o)^2\le s^2$. Every $i\le T$ is reached from $0$ by at most one dyadic block of each length $2^j$, $0\le j\le k$. There are $2^{k-j}$ blocks of length $2^j$, and by Lemma~\ref{incr} the increment over each of them has second moment at most $s^2(2^j+2)/(2T)\le\frac32s^22^j/T$. So the maximum of the squared increments over the blocks of length $2^j$ has mean at most $\frac32s^2$. Add the $k+2$ norms in $L^2$.
\end{proof}

\section{All graphs of bounded degree: proof of Theorem~\ref{two}}

Let $\mu=0$ and $\eps>0$, and let $T=2^k$ and $R_k=\eta T^{1/4}/k$ with a small $\eta>0$ that is chosen below. Write $f_0=X'+X''$, where $X'$ is $f_0\one\{|f_0|\le R_k\}$ minus its mean and $X''$ is $f_0\one\{|f_0|>R_k\}$ minus its mean. Let $f'$ and $f''$ be the processes with these initial values.

\emph{Large values.} We have $\Var X''\le\E[f_0^2;|f_0|>R_k]$. By Lemma~\ref{max}
\[
\Pb\Bigl(\max_{T\le n\le2T}|f''_n(o)|>\eps\Bigr)\le\frac C{\eps^2}(k+1)^2\,\E[f_0^2;|f_0|>R_k].
\]
The sum over $k$ is finite, because $\sum_k(k+1)^2\one\{R_k<|f_0|\}\le C'(1+\log^+|f_0|)^3$.

\emph{Small values.} Let $n\in[T,2T]$ be an integer. Outside an event of probability at most $e^{-n/30}$ we have $Q_n\le6n^{-1/2}$, so $\max_vm_n(v)\le Q_n^{1/2}\le3n^{-1/4}$. Given the clocks, Bernstein's inequality gives
\[
\Pb(|f'_n(o)|>\eps)\le2\exp\Bigl(-\frac{\eps^2}{2(6\,\E f_0^2\,T^{-1/2}+2R_kT^{-1/4}\eps)}\Bigr)\le2e^{-2k}\le2T^{-2},
\]
if $\eta$ is small in terms of $\eps$ and $k$ is large. These bounds are summable over $n\in[T,2T]$ and then over $k$.

Apply~\eqref{real} to the events that $|f'_t(o)|\ge\eps$ or $|f''_t(o)|\ge\eps$ for some $t\in[T,2T]$, and the Borel-Cantelli lemma. So $\limsup_t|f_t(o)|\le2\eps$ almost surely. Let $\eps\to0$.\qed

\section{Grids: proof of Theorem~\ref{grid}}

Constants $C,c>0$ depend only on $G$ and may change. We call a probability \emph{negligible} if it is smaller than every power of $1/t$ for large $t$, and an event negligible if its probability is. We first show that it is enough to prove~\eqref{claim} almost surely for all large $t$.

\emph{From~\eqref{claim} to the theorem.} Let $X(v)\ge0$ be independent and identically distributed with finite mean. List $V$ by the distance from $o$. By the strong law of large numbers and~\eqref{hyp}, almost surely $\sum_{v\in B(o,r)}X(v)\le C(1+\E X)r^d$ for all large $r$; if $\E X>0$, the bound is $C\,\E X\,r^d$. Split into the ball of radius $\sqrt t$ and the shells between $2^j\sqrt t$ and $2^{j+1}\sqrt t$. By~\eqref{claim}
\[
\limsup_{t\to\infty}\sum_vm_t(v)X(v)\le C\sum_{j\ge0}2^{-j(d+1)}2^{(j+1)d}\,\E X\le C\,\E X .
\]
Let $H=f_0\one\{|f_0|\le R\}$. The process with the bounded initial values $H$ converges to $\E H$ almost surely~\cite{EPP}. So $\limsup_t|f_t(o)-\mu|\le C\,\E|f_0-H|+|\E H-\mu|$, which tends to $0$ as $R\to\infty$.

By~\eqref{real} and the Borel-Cantelli lemma it is enough to show that~\eqref{claim} fails at the integer time $t$ with negligible probability: for the times in $[t-1,t]$ use the set of rows that satisfy~\eqref{claim} with the fixed parameter $t$, which changes only the constant. This is done in four steps.

\paragraph{Step 1: sum of squares.} Let $h\ge0$ with $\sum h=1$. The bound $p_t\le Ct^{-d/2}$ holds for all $t>0$, since $p_t\le1$. Since $\En(P_sh)\le\En(h)$, for all $t>0$
\[
|h|^2\le t\,\En(h)+|P_th|^2\le t\,\En(h)+Ct^{-d/2} ,
\]
and the choice $Ct^{-d/2}=|h|^2/2$ gives the Nash inequality $\En(h)\ge c_0|h|^{2+4/d}$. So $\En(m_t)\ge c_0Q_t^{1+a}$ with $a=2/d$. Let $\Phi(Q)=\exp(-Q^{-a})$. If a ring lowers $Q$ by $\ell Q^{1+a}$, then $(Q-\ell Q^{1+a})^{-a}\ge Q^{-a}+a\ell$, so $\Phi$ is multiplied by at most $e^{-a\ell}$. Here $\ell_e=(\delta_em)^2/(2Q^{1+a})$ and $\sum_e\ell_e\ge c_0/2$, so $\sum_e(1-e^{-a\ell_e})\ge g$ with some $g>0$. Hence $\E\Phi(Q_t)\le e^{-gt}$, and for a large constant $K$
\[
\Pb(Q_t\ge Kt^{-d/2})\le e^{-gt+K^{-a}t}\le e^{-gt/2} .
\]
This holds for every starting vertex.

\paragraph{Step 2: the largest weight.} Write $M_t=M''M'$, where $M'$ and $M''$ are given by the clocks in the first and the second half of $[0,t]$. Then
\begin{equation}\label{split}
m_t(v)=\sum_w\alpha(w)\beta(w),
\end{equation}
where $\alpha$ and $\beta$ have the laws of the fragmentation from $o$ and from $v$ at time $t/2$, and they are independent. By the Cauchy-Schwarz inequality and Step~1, $m_t(v)\le Ct^{-d/2}$ outside an event of probability at most $2e^{-gt/4}$. Take the union over the at most $Ct^{2d}$ vertices with $\dist(o,v)\le t^2$. For $\dist(o,v)>t^2$, $\E m_t(v)=p_t(o,v)$ is at most the probability that a Poisson variable with mean $Dt$ is at least $\dist(o,v)$, which is at most $e^{-\dist(o,v)}$ for large $t$. So by Markov's inequality and a union bound~\eqref{claim} fails for one of these $v$ with negligible probability. In particular $\max_vm_t(v)\le Ct^{-d/2}$ outside a negligible event.

\paragraph{Step 3: mass far away.} Let $\tau=t/2$ and $A(r)=\sum_{\dist(o,w)\ge r\sqrt t}m_\tau(w)$. We show that, outside a negligible event,
\begin{equation}\label{far}
A(r)\le Cr^{-(d+1)}\qquad\text{for all }r\ge1 .
\end{equation}
By monotonicity it is enough to treat integers $r$. Let $r_1=t^{1/(40(d+1))}$.

\emph{Case $r\ge r_1$.} By~\eqref{hyp}, $\E A(r)\le Ce^{-cr}$. So $\Pb(A(r)>r^{-(d+1)})\le Cr^{d+1}e^{-cr}$, and the sum over $r\ge r_1$ is negligible.

\emph{Case $r<r_1$.} Let $\psi=\one\{\dist(o,\cdot)\ge r\sqrt t\}$, $u_s=P_{\tau-s}\psi\in[0,1]$ and $N_s=\sum_wm_s(w)u_s(w)$, where $(m_s)$ is the fragmentation from $o$. Then $N$ is a martingale with $N_\tau=A(r)$. Let $s_0=\tau^{1/4}$.

At time $s_0$: if $\dist(o,w)\le\frac12\sqrt t$, then $u_{s_0}(w)\le Ce^{-cr}$ by~\eqref{hyp}. The mass of $m_{s_0}$ at distance larger than $\frac12\sqrt t$ has negligible mean, because the walk would need that many steps in a time of order $t^{1/4}$. So $N_{s_0}\le Ce^{-cr}+1/t$ outside a negligible event.

After time $s_0$: a ring of $e$ changes $N$ by $-\frac12(\delta_em_s)(\delta_eu_s)$. By Step~1 and since $Q$ does not increase, outside a negligible event that is determined at time $s_0$ we have $\max_vm_s(v)\le Q_{s_0}^{1/2}\le\beta_0:=Cs_0^{-d/4}\le Ct^{-1/16}$ for all $s\ge s_0$. So the jumps of $N$ are at most $\beta_0$, and its predictable quadratic variation satisfies
\[
d\langle N\rangle_s\le\frac{\beta_0}4\sum_{e=xy}(m_s(x)+m_s(y))(\delta_eu_s)^2ds=\frac{\beta_0}4\sum_xm_s(x)\Gamma_s(x)\,ds,\quad\Gamma_s(x)=\sum_{y\sim x}(u_s(y)-u_s(x))^2 .
\]
The process $\sum_wm_s(w)u_s(w)^2$ lies in $[0,1]$, and its drift is $\frac12\sum_xm_s(x)\Gamma_s(x)$, because $(\frac{d}{ds}+\mathcal L)u_s^2=\frac12\Gamma_s$. So for $J=\int_{s_0}^\tau\sum_xm_s(x)\Gamma_s(x)\,ds$ the conditional expectation of the integral over $[s,\tau]$ given the process up to time $s$ is at most $2$, for every $s$. Hence $\E J^i\le i!\,2^i$ for all $i$, $\E e^{J/4}\le2$, and $J\le(\ln t)^2$ outside a negligible event. Freedman's inequality with deviation $x=t^{-1/40}$, $\langle N\rangle\le Ct^{-1/16}(\ln t)^2$ and jumps at most $Ct^{-1/16}$ gives
\[
\Pb(N_\tau-N_{s_0}>x)\le\exp\bigl(-c\,t^{1/80}/(\ln t)^2\bigr)+\text{negligible} .
\]
So $A(r)\le Ce^{-cr}+2t^{-1/40}\le Cr^{-(d+1)}$ for all integers $r<r_1$, outside a negligible event.

\paragraph{Step 4: conclusion.} By Step~2 only the vertices $v$ with $\dist(o,v)\le t^2$ and $\rho=\dist(o,v)/\sqrt t\ge2$ are left. In~\eqref{split} every $w$ has distance at least $\frac12\rho\sqrt t$ from $o$ or from $v$. So $m_t(v)$ is at most
\[
\max\beta\cdot\sum_{\dist(o,w)\ge\rho\sqrt t/2}\alpha(w)+\max\alpha\cdot\sum_{\dist(v,w)\ge\rho\sqrt t/2}\beta(w)\le Ct^{-d/2}\rho^{-(d+1)}
\]
outside a negligible event, by Steps~2 and~3 for the fragmentations from $o$ and from $v$ at time $t/2$. Take the union over the at most $Ct^{2d}$ vertices $v$. This proves~\eqref{claim}.\qed

\section{Unbounded values: proof of Theorem~\ref{counter}}

\paragraph{The graph.} Let $0<c<1/\ln(b+1)$. Put $T_k=2^{k^2}$ and $L_k=\max(1,\lfloor c\ln T_k\rfloor)$. Take a ray $o=r_0,r_1,r_2,\dots$. For $k\ge1$ attach at $r_k$ a $b$-ary tree of depth $L_k$ with root $r_k$. Identify each of its $b^{L_k}$ leaves $w$ with a vertex of its own copy $Z_w$ of $\Z^2$. The leaves have degree $5$, the inner vertices of the trees degree $b+1$, and the $r_k$ degree $b+2$.

Fix $k$ and write $T,L$ for $T_k,L_k$, and $n=L+k$. The path from a leaf $w$ of the $k$-th tree to $o$ has $n$ edges. We have $(b+2)^k=T^{o(1)}$ and $2^k=T^{o(1)}$ as $k\to\infty$.

\paragraph{The initial values.} Let $p<p'<p_b$ and $\Pb(f_0>x)=x^{-p'}$ for $x\ge1$. Then $f_0\in L^p$ and $f_0\ge1$.

\paragraph{Step 1: a fast transfer.} Fix a leaf $w$ and a time $s$. Let $S$ be the following event: the first ring after $s$ at an edge of $w$ is on the path to $o$; the first ring after that at an edge of the next vertex of the path is on the next edge of the path; and so on until $o$ is reached, all within time $2n$. Values are nonnegative, and a vertex keeps its value until one of its edges rings. So on $S$ there is a time $t\in(s,s+2n]$ with $f_t(o)\ge2^{-n}f_s(w)$. The vertices on the path before $o$ are $w$ with degree $5\le b+2$, then $L-1$ inner vertices of the tree with degree $b+1$, and $r_k,\dots,r_1$ with degree $b+2$. All degrees are at least $4$. Which edge rings first is independent of the waiting times, and the sum of the waiting times has mean at most $n/4$. So
\[
\Pb(S)\ge\sigma:=\tfrac12(b+1)^{-L}(b+2)^{-k-1}=T^{-c\ln(b+1)-o(1)} .
\]
The event $S$ depends only on the clocks in $(s,s+2n]$.

\paragraph{Step 2: a large value stays near the leaf.} For $v\in Z_w$ let $h=h^{w,v}$ be the following process on $Z_w$: $h_0=\one_v$, rings inside $Z_w$ average as usual, and a ring of the tree edge at $w$ halves $h(w)$. Since all values are nonnegative, $f_s\ge f_0(v)h_s$ on $Z_w$. The expectation $\hat p_s(w,v)=\E h_s(w)$ is the kernel of the walk on $\Z^2$ that crosses each edge at rate $\frac12$ and is killed at rate $\frac12$ in $w$. So $\hat p_s\le C/s$. Let $\Sigma(s)=\sum_v\hat p_s(w,v)$ be its survival probability from $w$.

\emph{Survival: $\Sigma(s)\ge c_1/\ln s$.} Let the free walk $(p_u)$ carry marks at rate $\frac12$ while it is in $w$. Decompose at the last mark before time $2s$:
\[
1=\Sigma(2s)+\tfrac12\int_0^{2s}p_u(0,0)\Sigma(2s-u)\,du\le\Sigma(s)\Bigl(1+\tfrac12\int_0^sp_u(0,0)\,du\Bigr)+\tfrac12\int_s^{2s}p_u(0,0)\,du .
\]
Since $p_u(0,0)\sim1/(2\pi u)$, the last term tends to $\ln2/(4\pi)<0.06$, and the bracket is $O(\ln s)$.

\emph{Second moment: $\E h_s(w)^2\le C/s^2$.} Without the halvings $h$ can only be larger, and then $h_s(w)\le(QQ')^{1/2}$ as in~\eqref{split}, with the sums of squares $Q,Q'$ of two independent fragmentations on $\Z^2$ at time $s/2$. Their expectations are at most $C/s$ by Step~1 of Section~5.

\emph{Many good starting points.} Let $B$ be the ball of radius $\sqrt T\ln T$ about $w$ in $Z_w$, so $|B|\le CT\ln^2T$, and let $\theta=c_2/(T\ln^3T)$. Let $s\in[T,2T]$. The mass $\sum_{v\notin B}\hat p_s(w,v)$ is negligible, and the $v\in B$ with $\hat p_s(w,v)<\theta$ contribute at most $\theta|B|\le Cc_2/\ln T$. So for small $c_2$ at least $c_3T/\ln T$ vertices $v\in B$ satisfy $\hat p_s(w,v)\ge\theta$. Let $s_i=T+2ni$ for $0\le i<I=\lfloor T/(2n)\rfloor$, and let $V^*=V^*_w$ be the set of the $v\in B$ with $\hat p_{s_i}(w,v)\ge\theta$ for at least $c_4I/\ln^3T$ indices $i$. The vertices outside $V^*$ account for at most $(c_4I/\ln^3T)|B|\le Cc_4IT/\ln T$ of the pairs $(v,i)$ with $\hat p_{s_i}(w,v)\ge\theta$. So for small $c_4$ we have $|V^*|\ge c_5T/\ln T$. The set $V^*$ is not random.

\emph{Long presence.} For $v\in V^*$ and such an index $i$ the Paley-Zygmund inequality gives
\[
\Pb\bigl(h_{s_i}(w)\ge\tfrac12\theta\bigr)\ge\frac{\theta^2}{4CT^{-2}}\ge\frac c{\ln^6T}.
\]
Let $U$ be the number of indices $i$ with $h_{s_i}(w)\ge\frac12\theta$. Then $\E U\ge2n_0$ with $n_0=c\,I/\ln^9T$, and since $U\le I$,
\begin{equation}\label{U}
\Pb(U\ge n_0)\ge\frac c{\ln^9T}.
\end{equation}

\paragraph{Step 3: long presence is used.} Fix $w$ and $v\in B$. Let $S_i$ be the event $S$ for $w$ and the time $s_i$. The event $\{h_{s_i}(w)\ge\frac12\theta\}$ is determined by the clocks up to $s_i$, and $S_i$ depends only on the clocks in $(s_i,s_{i+1}]$. So the probability that $U\ge n_0$ and that $h_{s_i}(w)\ge\frac12\theta$ and $S_i$ occur together for no $i$ is at most
\[
(1-\sigma)^{n_0}\le e^{-\sigma n_0},\qquad\sigma n_0=T^{1-c\ln(b+1)-o(1)} .
\]
The exponent is positive. So outside an event whose probability is smaller than every power of $1/T$ this happens for none of the at most $b^L|B|$ pairs $(w,v)$.

\paragraph{Step 4: some leaf has a large value.} Let $\Lambda=2^{n+1}(\ln T)/\theta=T^{1+c\ln2+o(1)}$. Call a leaf $w$ \emph{good} if $f_0(v)\ge\Lambda$ for some $v\in V^*_w$, and $U\ge n_0$ for the first such $v$ in a fixed order. This event depends on the initial values in $Z_w$, on the clocks inside $Z_w$ and on the clock of the tree edge at $w$. So the events for different leaves are independent, and by~\eqref{U} each has probability at least
\[
\frac c{\ln^9T}\cdot\frac12\min\bigl(1,|V^*|\Lambda^{-p'}\bigr).
\]
So the expected number of good leaves is at least the minimum of $T^{c\ln b-o(1)}$ and $T^{\gamma-o(1)}$ with
\[
\gamma=c\ln b+1-p'(1+c\ln2).
\]
We have $\gamma>0$ if and only if $p'<(1+c\ln b)/(1+c\ln2)$, and for $c\to1/\ln(b+1)$ the right side tends to $p_b$. So if $c$ is close enough to $1/\ln(b+1)$, in terms of $p'$, the probability that there is no good leaf is at most $\exp(-T^{\gamma'})$ for some $\gamma'>0$ and all large $k$.

\paragraph{Step 5: conclusion.} Outside an event whose probability is summable in $k$ there are a good leaf $w$, a vertex $v\in V_w^*$ with $f_0(v)\ge\Lambda$ and an index $i$ such that $f_{s_i}(w)\ge\frac12\Lambda\theta$ and $S_i$ occurs. Then $f_t(o)\ge2^{-n}\cdot\frac12\Lambda\theta=\ln T_k$ for some $t\in[T_k,2T_k+2n]$. By the Borel-Cantelli lemma $\limsup_tf_t(o)=\infty$ almost surely.

\paragraph{One graph for all $p<p_b$.} In the argument $c$ depends on $p'$. Let $c^{(1)}<c^{(2)}<\cdots$ be numbers in $(0,1/\ln(b+1))$ with the limit $1/\ln(b+1)$. Let $(c_k)$ be a sequence that takes each of the values $c^{(j)}$ infinitely often and no other value, and use $c_k$ for the depth of the $k$-th tree. For a given $p$ choose $p'$ and a suitable value of $c$, and apply the argument to the infinitely many $k$ with $c_k=c$. It uses only the $k$-th tree and the ray up to $r_k$.\qed

\section{Non-amenable graphs: proof of Proposition~\ref{nonam}}

On a non-amenable graph $\En(h)\ge g|h|^2$ for some $g>0$, so $\E Q_t\le e^{-gt/2}$. Let $\mu=0$. For an integer $t$ split the initial values at the level $R_t=e^{gt/4}$ and centre both parts. The part with $|f_0|\le R_t$ contributes a random variable with second moment at most $\E Q_t\,R_t\,\E|f_0|\le e^{-gt/4}\E|f_0|$. The other part has $L^1$ norm at most $2\E[|f_0|;|f_0|>R_t]$, and the sum of these norms over $t$ is at most $C\,\E|f_0|(1+\log^+|f_0|)<\infty$. Both bounds are summable, so Markov's inequality, the Borel-Cantelli lemma and~\eqref{real} give the claim.\qed

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{Ei} A.~Eide. Concentration and central limit theorem for the averaging process on $\mathbb Z^d$. arXiv:2404.02351, 2024.
\bibitem{EPP} D.~Elboim, Y.~Peres, R.~Peretz. The edge-averaging process on graphs with random initial opinions. \emph{Proceedings of the National Academy of Sciences}, 2025. arXiv:2504.19942.
\bibitem{GV} N.~Gantert, T.~Vilkas. The averaging process on infinite graphs. \emph{Latin American Journal of Probability and Mathematical Statistics} 22 (2025), 815--823. arXiv:2408.06859.
\bibitem{HS} W.~Hebisch, L.~Saloff-Coste. Gaussian estimates for Markov chains and random walks on groups. \emph{The Annals of Probability} 21 (1993), 673--709.
\bibitem{Z} J.~Zuo. Edge-averaging dynamics on finite graphs: moment dependence. arXiv:2605.08783, 2026.
\end{thebibliography}
\end{document}